\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=23mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Finite-time non-Gaussian advantage in curvature-capped cyclic erasure},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\Lip}{Lip}
\allowdisplaybreaks[2]
\title{Finite-time non-Gaussian advantage in\\curvature-capped cyclic erasure}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com \quad ORCID: 0009-0004-1291-515X}
\date{Revision 1 (disclosure update) --- 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider one-dimensional overdamped Langevin erasure with a harmonic initial and returned Hamiltonian and a global two-sided curvature constraint $m\le U_t''\le1$, for fixed $0<m<1$. The logical error is the probability of the positive half-line immediately upon return. For every fixed target $0<\varepsilon<1/2$, we prove that a deterministic smooth nonquadratic driving path followed by a permitted return quench beats every admissible protocol with a Gaussian terminal law at all sufficiently large finite durations, even if the competing intermediate potentials and states are non-Gaussian. The Gaussian bound follows from a path-independent variance noncompression inequality and the exact cyclic free-energy identity. A smooth convex likelihood hinge far in the positive tail decreases relative entropy on an implicitly constrained error-equality branch. A further tilt produces strict error slack. Logarithmic Sobolev and transportation inequalities yield explicit uniform finite-time tracking, dissipation and full work estimates, including the return quench. The result is a strict separation rather than a global optimum or a sharp duration threshold. Two deterministic floating-point diagnostics illustrate the construction without entering its proof.
\end{abstract}

\section{Introduction}
Finite-time erasure involves both the final probability law and the cost of reaching it. Under full microscopic control, Proesmans, Ehrich and Bechhoefer developed finite-time work bounds and optimization over final laws, including partial erasure and relaxation of a local-equilibrium endpoint constraint \cite{proesmansprl,proesmanspre}. Their cyclic setup uses an initial equilibrium, a logical partition, and inverse transport control. More recently Tojo, Nagase, Funo and Sagawa developed a general free-endpoint optimal-transport framework \cite{tojo}. In particular, the arXiv version's Secs.~IV.3 and IV.4 treat quadratic-potential work and information erasure, respectively. These results motivate optimizing the terminal distribution but do not impose the global physical Hessian cap considered here. An endpoint admissible for an unrestricted transport problem need not be reachable under this cap.

We ask whether an actual finite-time, curvature-capped, cyclic physical protocol can have lower average work than \emph{every} protocol whose terminal law is Gaussian. We do not restrict the comparator to quadratic controls, fixed-width states, or Gaussian intermediate histories. Cyclicity refers only to the Hamiltonian, not the law. Returning to the original potential carries work even when it leaves the terminal density unchanged. We explicitly account for that work and retain the endpoint mean and variance terms in the free energy.

The proof has three ingredients. First, the curvature ceiling makes variance noncompression an all-history constraint. Second, a bounded-curvature convex perturbation of the Gaussian log likelihood provides a strict thermodynamic improvement at fixed logical error, then a strict error margin. Third, an actual SDE driven by the interpolating physical potential tracks its instantaneous Gibbs law with quantitative estimates. The strict advantage consequently persists at finite time. Our result is distinct from unrestricted control optimization; we make no exhaustive priority claim.

\section{Model and main theorem}
We use dimensionless units with thermal energy, mobility and diffusion coefficient equal to one. Write $\phi$ and $\Phi$ for the standard normal density and distribution function, respectively. The initial potential and law are
\begin{equation}
 U_0(x)=\tfrac12x^2,\qquad p_0(x)=\phi(x).
\end{equation}
The physical dynamics are
\begin{equation}\label{eq:sde}
 \dd X_t=-U_t'(X_t)\dd t+\sqrt{2}\,\dd B_t,
 \qquad m\le U_t''(x)\le1\quad (x\in\R),
\end{equation}
where $B_t$ is standard Brownian motion, $m\in(0,1)$ is fixed, and the potential is deterministic and smooth on driving segments. The final Hamiltonian is exactly $U_0$, reached by a permitted instantaneous return quench. A quench changes the Hamiltonian but not the law. We require a well-defined finite-work protocol (positive infinite work cannot improve a lower bound); the smooth segments have finite affine forces at zero and the usual finite-work diffusion regularity. There is no feedback, random control, additional reservoir or independent prescribed bound on the affine force. All constructed controls have finite affine force. The same identities apply across any permitted potential jumps.

Let $p_t$ be the actual law and $A=(0,\infty)$. The erased bit is read immediately at the return, without post-quench relaxation. For fixed $\varepsilon\in(0,1/2)$, admissibility requires $p_\tau(A)\le\varepsilon$. Average work is work done on the system:
\begin{equation}\label{eq:work}
 W=\int_{\text{driving}}\E_{p_t}\partial_t U_t\,\dd t
 +\sum_{\text{quenches}}\E_{p_t}(U_{t+}-U_{t-}).
\end{equation}
Define $z=\Phi^{-1}(1-\varepsilon)>0$ and $B=z^2/2$; the scalar $B$ is unrelated to the Brownian motion $B_t$.

\begin{theorem}[Strict physical separation]\label{thm:main}
For every fixed $m\in(0,1)$ and $\varepsilon\in(0,1/2)$:
\begin{enumerate}
\item Every admissible protocol of duration $\tau>0$ with a Gaussian terminal law satisfies
\begin{equation}\label{eq:gaussbound}
 W_G\ge B+\frac{z^2}{\tau}.
\end{equation}
No assumption on Gaussianity at intermediate times is needed.
\item There exist a fixed smooth potential perturbation $V$, a fixed schedule $\theta(s)=3s^2-2s^3$ on $[0,1]$, positive numbers $\delta,\Delta$, and finite $\tau_0$, all specified below, such that for every $\tau\ge\tau_0$ the drive
\begin{equation}\label{eq:protocol}
 U_t=U_0+\theta(t/\tau)V\quad (0\le t<\tau),\qquad U_\tau=U_0
\end{equation}
(with the final quench) satisfies the global cap and
\begin{equation}\label{eq:result}
 p_\tau(A)\le\varepsilon-\delta/2,\qquad W\le B-\Delta.
\end{equation}
In particular its actual terminal law is non-Gaussian and its work advantage over any Gaussian-terminal comparator at the same duration is at least $\Delta+z^2/\tau$.
\end{enumerate}
\end{theorem}
The threshold is a sufficient value determined by exact integrals and unique scalar roots; it is not a sharp transition. All parameters are chosen before rescaling the time. This is a pointwise-in-$(m,\varepsilon)$ theorem; no assertion of uniformity at the excluded parameter endpoints is made.

\section{Cyclic work and the Gaussian-terminal bound}\label{sec:gaussian}
Set $v_t=-U_t'-\partial_x\log p_t$, so the Fokker--Planck equation is $\partial_t p_t=-\partial_x(p_tv_t)$. Let
\[
 I_t=\int_{\R}p_tv_t^2\,\dd x,\qquad
 F(p,U)=\int_{\R}p(U+\log p)\,\dd x.
\]
On a smooth segment the continuity equation, normalization and integration by parts give
\begin{align}
 \frac{\dd}{\dd t}F(p_t,U_t)
 &=\E_{p_t}\partial_tU_t+
 \int p_tv_t(U_t'+\partial_x\log p_t)\,\dd x\notag\\
 &=\E_{p_t}\partial_tU_t-I_t.\label{eq:free}
\end{align}
There is no extra factor of two in $I_t$ with diffusion coefficient one.
At a potential jump $U_-\to U_+$ the density is unchanged and the jump in $F$ is exactly $\E_p(U_+-U_-)$. Since $p_0=e^{-U_0}/\int e^{-U_0}$ and the returned Hamiltonian equals $U_0$, summing Eq.~\eqref{eq:free} and all jumps gives
\begin{equation}\label{eq:cycle}
 \boxed{W=\KL(p_\tau\Vert p_0)+\int_0^\tau I_t\,\dd t,}
 \qquad \KL(p\Vert q)=\int p\log(p/q)\,\dd x.
\end{equation}
This is a physical free-energy difference, not an entropy-only width cost. Although the equilibrium partition functions cancel over the cycle, the actual mean and variance energies need not cancel.

The chain rule is the standard Fokker--Planck entropy dissipation identity. For the finite-work smooth diffusion setting it can be justified by localizing in space and regularizing the logarithm, then passing to the entropy and Fisher information limits. On compact smooth segments the cap ensures a globally Lipschitz drift of at most linear growth, with finite second moments by the It\^o moment estimate. This gives integrability of the quadratic potential and allows the continuity identity for the mean by cutoff. The constructed path below has stronger, uniform Gaussian-tail moment control. Formula \eqref{eq:cycle} is used only for well-defined physical work; no indefinite subtraction of infinite quantities is permitted.

\begin{lemma}[All-history variance noncompression]\label{lem:var}
Writing $M_t=\E X_t$ and $S_t=\Var(X_t)$, every admissible protocol satisfies
\begin{equation}\label{eq:var}
 1\le S_t\le m^{-1}+(1-m^{-1})e^{-2mt}.
\end{equation}
\end{lemma}
\begin{proof}
It\^o's formula yields $M_t'=-\E U_t'(X_t)$ and
\[
 S_t'=2-2\Cov(X_t,U_t'(X_t)).
\]
With an independent copy $Y_t$ of $X_t$,
\begin{align*}
 2\Cov(X_t,U_t'(X_t))
 &=\E[(X_t-Y_t)(U_t'(X_t)-U_t'(Y_t))],\\
 m(X_t-Y_t)^2&\le (X_t-Y_t)(U_t'(X_t)-U_t'(Y_t))
 \le(X_t-Y_t)^2 .
\end{align*}
The last inequalities hold pointwise, including for $X_t<Y_t$. Thus $mS_t\le\Cov\le S_t$, implying $2-2S_t\le S_t'\le2-2mS_t$. Solve these inequalities with $S_0=1$. Potential jumps preserve the law, so the inequalities persist across them.
\end{proof}

If $p_\tau=N(\mu,S)$, then $p_\tau(A)=\Phi(\mu/\sqrt S)\le\varepsilon$ implies $\mu\le-z\sqrt S$. Since $S\ge1$,
\begin{equation}\label{eq:klgauss}
 \KL(N(\mu,S)\Vert\phi)
 =\frac{\mu^2+S-1-\log S}{2}\ge \frac{z^2}{2}=B.
\end{equation}
The full $S-1-\log S$ contribution has the correct sign. Furthermore $M_t'=\int p_tv_t\,\dd x$, so Jensen's inequality and Cauchy--Schwarz in time give
\[
 \int_0^\tau I_t\,\dd t\ge
 \int_0^\tau (M_t')^2\,\dd t\ge\frac{(M_\tau-M_0)^2}{\tau}
 \ge\frac{z^2}{\tau}.
\]
Combining these with Eq.~\eqref{eq:cycle} proves Eq.~\eqref{eq:gaussbound}. This argument has not closed the dynamics in a Gaussian ansatz.

The comparison class is nonempty. A unit-curvature trap $U_t(x)=x^2/2+d(t)x$ with smooth $d(0)=0$ maintains variance one and has mean $-\int_0^t e^{-(t-s)}d(s)\,\dd s$. A nonnegative, nonzero smooth function $d$ on the driving interval, scaled by a finite constant, can achieve any prescribed negative terminal mean at any fixed positive duration. The return quench then makes the Hamiltonian cyclic, and work is finite. Thus the bound is not a vacuous separation.

\section{An exact static improvement by a convex likelihood hinge}\label{sec:static}
Start from $q=N(-z,1)$, which has $q(A)=\varepsilon$ and $\KL(q\Vert p_0)=B$. Define $f_z=\phi(z)>0$ and
\begin{align}
 R&=\max\{1,\,1+(1-\varepsilon)/f_z-z\},\\
 k(s)&=\begin{cases}
 \exp(4-1/[s(1-s)]), &0<s<1,\\
 0,&\text{otherwise},
 \end{cases}\\
 g(x)&=\int_0^1 (x-R-s)_+ k(s)\,\dd s,\label{eq:hinge}
\end{align}
where $u_+=\max(u,0)$. The bump is smooth with all derivatives zero at its two boundary points, and $0\le k\le1$ since $s(1-s)\le1/4$. Hence
\[
 g''(x)=k(x-R),\quad 0\le g'\le1,\quad 0\le g(x)\le(x-R)_+.
\]
The smooth convex function $g$ is zero for $x\le R$, strictly positive for $x>R$, and affine for $x\ge R+1$. Its curvature, not the function itself, has compact support.

For $(a,b)\in\R^2$ take the exponential family
\begin{equation}\label{eq:family}
 p_{a,b}(x)=\frac{q(x)e^{ag(x)+bx}}{Z(a,b)},\qquad
 Z(a,b)=\E_q e^{ag(X)+bX}.
\end{equation}
The normalizer is finite and strictly positive for all real parameters; on compact parameter neighborhoods the exponential-linear factors and all polynomial factors are dominated by Gaussian tails. This justifies differentiation of all the moments, tail probabilities and KL expressions below, to all finite orders. For fixed test functions with at most polynomial growth (including indicators), derivatives in $a$ and $b$ are covariances with $g$ and $X$, respectively.

\begin{lemma}[Strict first variation on the error constraint]\label{lem:variation}
Let $T(a,b)=p_{a,b}(A)$ and $J(a,b)=\KL(p_{a,b}\Vert p_0)$. For each real $a$ there is a unique $b(a)$ with $T(a,b(a))=\varepsilon$. This root is smooth locally around zero and $b(0)=0$. Moreover,
\begin{equation}\label{eq:c}
 \left.\frac{\dd}{\dd a}J(a,b(a))\right|_{a=0}=-c,
 \quad
 c=z\left(\E_q[(X+z)g(X)]-\frac{1-\varepsilon}{f_z}\E_q g(X)\right)
 \ge z\E_qg(X)>0.
\end{equation}
\end{lemma}
\begin{proof}
At $(0,0)$ the derivatives of the tail are
\begin{align}
 T_b&=\Cov_q(1_A,X)=\E_q[(X+z)1_A]=\int_z^\infty y\phi(y)\,\dd y=f_z,\notag\\
 T_a&=\Cov_q(1_A,g)=(1-\varepsilon)\E_qg.
\end{align}
The second identity uses $g1_A=g$. The implicit function theorem applies because $f_z>0$ and yields
\begin{equation}\label{eq:bprime}
 b'(0)=-\frac{1-\varepsilon}{f_z}\E_qg .
\end{equation}
For every fixed real $a,b$, positivity of the density gives
\[
 T_b=T(1-T)(\E[X\mid A]-\E[X\mid A^c])>0,
\]
where expectations are under $p_{a,b}$. For $b\to+\infty$, the unnormalized mass of $A^c$ is bounded by the integral of $q e^{ag}$ on $A^c$, whereas $Z(a,b)\ge e^b\int_1^2 q e^{ag}\,\dd x$. The tail tends to one. For $b\to-\infty$ the analogous bound on $[-2,-1]$ shows the tail tends to zero. Thus the equality root exists uniquely for all $a$, and it agrees with the local implicit branch.

At zero, $\log(q/p_0)=-zx-B$. The derivative of the log-density term in KL integrates to zero by normalization. Differentiating along $b(a)$ and using $\Var_q(X)=1$ gives
\begin{align*}
 \left.\frac{\dd}{\dd a}J(a,b(a))\right|_0
 &=\Cov_q(\log(q/p_0),g+b'(0)X)\\
 &=-z\left(\E_q[(X+z)g]+b'(0)\right)=-c.
\end{align*}
On $g>0$, $X>R$ and $X+z-(1-\varepsilon)/f_z>R+z-(1-\varepsilon)/f_z\ge1$. Since $q$ is strictly positive everywhere, $\E_qg>0$. This proves Eq.~\eqref{eq:c} for every fixed allowed $\varepsilon$. Gaussian integration by parts also gives $\E_q[(X+z)g]=\E_qg'$ with vanishing boundary term by linear growth.
\end{proof}

The perturbation softens the positive-tail curvature rather than increasing it. Its effect on the tail probability is compensated by a negative tilt. The cost gain from the far-tail change exceeds the cost of the compensating tilt: this is the content of the strict derivative in Eq.~\eqref{eq:c}. Moving likelihood only near the logical boundary need not have this sign.

\subsection{Terminating selections: strict gap and error slack}
The following definitions involve exact quantities, not numerical tolerances.
\begin{enumerate}
\item Let $a=(1-m)2^{-n}$ for the least integer $n\ge1$ with
\[
 J(a,b(a))\le B-ca/2.
\]
Since $J(0,0)=B$ and the derivative on the branch is $-c<0$, this set is nonempty; also $0<a\le(1-m)/2$.
\item Let $h=2^{-j}$ for the least integer $j\ge1$ with
\[
 J(a,b(a)-h)\le B-ca/4.
\]
This set is nonempty by continuity at $h=0$ and the strict slack from the first selection.
\item Freeze $\beta=b(a)-h$, $q_*=p_{a,\beta}$, and
\begin{equation}\label{eq:slack}
 \delta=\varepsilon-q_*(A)>0,\qquad \Delta=ca/8>0.
\end{equation}
\end{enumerate}
The strict positivity of $\delta$ follows from monotonicity in $b$, not from an estimate of any finite-time error. Writing $J_*=\KL(q_*\Vert p_0)$, we have $J_*\le B-2\Delta$.

The potential realizing $q_*$ is
\begin{equation}\label{eq:v}
 U_*=U_0+V,\qquad V(x)=(z-\beta)x-ag(x).
\end{equation}
This follows directly from Eq.~\eqref{eq:family}; additive normalization constants are physically irrelevant. The cap and force bounds are
\begin{equation}\label{eq:physical}
 m< (1+m)/2\le1-a\le U_*''=1-ag''\le1,
 \qquad \|V'\|_\infty\le D:=|z-\beta|+a .
\end{equation}
In particular, $U_*$ is smooth and confining with a bounded-force perturbation of the initial trap. Its nonconstant curvature implies that $q_*$ is not Gaussian. We have not yet asserted anything about Gaussianity of the actual driven law. The strict inequality $J_*<B$ is only a static ingredient; finite-time realization is required.

\section{A physical finite-time drive}\label{sec:tracking}
Use the explicit open-loop protocol \eqref{eq:protocol}, with its prequench limit $U_{\tau^-}=U_*$ and a final instantaneous return. The schedule $\theta(s)=3s^2-2s^3$ is smooth and nondecreasing on $[0,1]$, has endpoint values 0 and 1, and vanishing first derivative at both endpoints. Write $K=\max_{[0,1]}\theta'=3/2$ and $L=KD$. At every driving time $1-a\le U_t''=1-a\theta(t/\tau)g''\le1$. The returned potential also satisfies the cap. This construction is directly in terms of physical potentials; no density is imposed via inverse control.

Let $q_t=e^{-U_t}/\mathcal Z_t$, $\mathcal Z_t=\int e^{-U_t}\,\dd x$, on the full smooth segment including the prequench endpoint. Let $p_t$ be the law generated by Eq.~\eqref{eq:sde}. Set
\[
 H_t=\KL(p_t\Vert q_t),\qquad
 I_t=\int p_t|\partial_x\log(p_t/q_t)|^2\,\dd x .
\]
The relative score equals $-v_t$, so this is exactly the physical $I_t$ in Eq.~\eqref{eq:cycle}.

We use two standard inequalities for normalized Gibbs laws with Hessian bounded below by $m$, with their constants in the present relative-density and quadratic-cost conventions:
\begin{equation}\label{eq:lsi}
 I_t\ge2mH_t,\qquad W_2(p_t,q_t)^2\le2H_t/m.
\end{equation}
The first is the Bakry--\'Emery logarithmic Sobolev inequality \cite{bakry}, and the second its quadratic transportation consequence \cite{otto}. Here $W_j$ is the Wasserstein distance of order $j$ for the usual Euclidean metric. All the Gibbs laws in the drive are globally smooth and strongly log-concave, so the same lower bound $m$ applies throughout.

Differentiation and the Fokker--Planck entropy balance give
\begin{equation}\label{eq:hbalance}
 H_t'=-I_t+(\E_{p_t}-\E_{q_t})\partial_tU_t .
\end{equation}
Indeed, $H_t=F(p_t,U_t)+\log\mathcal Z_t$ and $\partial_t\log\mathcal Z_t=-\E_{q_t}\partial_tU_t$. The normalizer derivative is essential. For this path the drift is $-x-\theta(t/\tau)V'(x)$, a smooth bounded perturbation of the Ornstein--Uhlenbeck drift with bounded spatial derivatives of the perturbation. Coupling to a stationary Ornstein--Uhlenbeck solution $Y_t$ with the same Brownian noise and initial coordinate gives
\[
 |X_t-Y_t|\le\int_0^t e^{-(t-s)}D\,\dd s=D(1-e^{-t}).
\]
Consequently all polynomial moments and some Gaussian exponential moments are uniformly finite. Uniform ellipticity gives smooth positive densities; the work forcing has at most linear growth. Equation \eqref{eq:hbalance} follows by cutoff and regularization of the relative logarithm in the Fokker--Planck chain rule, passing to the entropy and Fisher information limits (equivalently, the standard entropy dissipation identity for smooth confining diffusions). The integrated inequality already suffices for the bounds; finite accumulated dissipation is a consequence below, not a separate adiabatic assumption.

Since $\Lip(\partial_t U_t)\le L/\tau$, Kantorovich duality, $W_1\le W_2$ and Eq.~\eqref{eq:lsi} yield
\begin{equation}\label{eq:entineq}
 H_t'\le-2mH_t+\frac{L}{\tau}\sqrt{2H_t/m},\qquad H_0=0.
\end{equation}
On $H_t>0$, the derivative of $\sqrt{H_t}$ is bounded above by $-m\sqrt{H_t}+L/(\tau\sqrt{2m})$. At zeros instead differentiate $\sqrt{H_t+\eta}$ for $\eta>0$: its derivative is bounded by $-m\sqrt{H_t+\eta}+m\sqrt\eta+L/(\tau\sqrt{2m})$. Integration from $\sqrt\eta$ and the limit $\eta\downarrow0$ prove
\begin{equation}\label{eq:tracking}
 \sqrt{H_t}\le\frac{L}{\sqrt2\,m^{3/2}\tau}(1-e^{-mt}),
 \qquad W_1(p_t,q_t)\le W_2(p_t,q_t)\le\frac{L}{m^2\tau}
\end{equation}
through the prequench endpoint. Thus the actual law is quantitatively close to the instantaneous Gibbs law without assuming equilibrium following.

Pinsker's inequality in the half-$L^1$ total variation convention yields a bound on the discontinuous indicator directly:
\begin{equation}\label{eq:error}
 |p_\tau(A)-q_*(A)|\le\sqrt{H_{\tau^-}/2}
 \le\frac{L}{2m^{3/2}\tau}.
\end{equation}
The density is unchanged by quench; there is no further waiting time. For $\tau\ge L/(m^{3/2}\delta)$, its error is at most $\varepsilon-\delta/2$.

Integrating Eq.~\eqref{eq:hbalance} with $H_0=0$ gives the physical dissipation bound
\begin{align}
 0\le\int_0^\tau I_t\,\dd t
 &=-H_{\tau^-}+\int_0^\tau(\E_{p_t}-\E_{q_t})\partial_tU_t\,\dd t\notag\\
 &\le\int_0^\tau (L/\tau)W_1(p_t,q_t)\,\dd t
 \le\frac{L^2}{m^2\tau}.\label{eq:diss}
\end{align}
No zero endpoint entropy or Fisher information is assumed.

\section{Full work and explicit sufficient duration}
In our protocol the physical work, with the return term and its sign, is
\begin{equation}\label{eq:fullwork}
 W=\int_0^\tau\frac{\theta'(t/\tau)}{\tau}\E_{p_t}V\,\dd t-\E_{p_\tau}V.
\end{equation}
The corresponding Gibbs-expectation expression is
\begin{align}
 W_{\mathrm{qs}}
 &=\int_0^\tau \E_{q_t}\partial_t U_t\,\dd t-\E_{q_*}V\notag\\
 &=-\log(\mathcal Z_*/\mathcal Z_0)-\E_{q_*}V
 =\KL(q_*\Vert p_0)=J_* .\label{eq:qs}
\end{align}
This uses the derivative of $-\log\mathcal Z_t$ and $\log(q_*/p_0)=-V-\log(\mathcal Z_*/\mathcal Z_0)$. In particular $W_{\mathrm{qs}}$ is not merely the work on the outward drive. To compare actual and Gibbs work, use Eq.~\eqref{eq:tracking} and the $D$-Lipschitz property of $V$. Since the schedule has nonnegative derivative with total integral one after rescaling, the driving and quench errors separately have absolute value at most $DL/(m^2\tau)$. Hence
\begin{equation}\label{eq:workbound}
 |W-J_*|\le\frac{2DL}{m^2\tau}=\frac{2KD^2}{m^2\tau}.
\end{equation}

As an independent consistency check using the cyclic identity,
\[
 \KL(p_\tau\Vert p_0)-J_*
 =H_{\tau^-}+(\E_{p_\tau}-\E_{q_*})\log(q_*/p_0).
\]
The log ratio is $D$-Lipschitz; therefore the absolute difference is bounded by $L^2/(2m^3\tau^2)+DL/(m^2\tau)$. Together with Eq.~\eqref{eq:diss} this also proves convergence of the full cyclic work to $J_*$; the direct two-work-term estimate \eqref{eq:workbound} is sharper for the chosen threshold.

Define the finite sufficient duration
\begin{equation}\label{eq:threshold}
 \boxed{\displaystyle \tau_0=\max\left\{
 \frac{KD}{m^{3/2}\delta},\quad
 \frac{2KD^2}{m^2\Delta}\right\}.}
\end{equation}
Every parameter in this expression is fixed before time rescaling, by Eqs.~\eqref{eq:hinge}--\eqref{eq:slack}, \eqref{eq:v} and the terminating selections. For every $\tau\ge\tau_0$, Eqs.~\eqref{eq:error} and \eqref{eq:workbound} give
\[
 p_\tau(A)\le\varepsilon-\delta/2,\qquad
 W\le J_*+\Delta\le B-\Delta.
\]
Equation \eqref{eq:gaussbound} now proves a gap of at least $\Delta+z^2/\tau$ versus any admissible Gaussian-terminal competitor at the same duration. If the actual finite-time $p_\tau$ were Gaussian, it would contradict that bound; thus it is necessarily non-Gaussian. This finishes the proof of Theorem~\ref{thm:main}. The conclusion is not inferred merely from the non-Gaussianity of $q_*$.

\section{Two reproducible deterministic diagnostics}
To illustrate the static selections and threshold arithmetic, the companion scripts were both executed for $m=0.5$ and $\varepsilon=0.4$. The first evaluates the hinge using 96-node Gauss--Legendre quadrature and evaluates the Gaussian and tilted moments by ordinary floating-point quadrature on intervals separated at $0,R,R+1$. The second reorganizes the first variation via Fubini, using the exact unit-Gaussian hinge and tail means:
\begin{align}
 \E_qg&=\int_0^1 k(s)[\phi(u)-u\Phi(-u)]\,\dd s,\notag\\
 \E_qg'&=\int_0^1 k(s)\Phi(-u)\,\dd s,\qquad u=R+s+z.
\end{align}
It evaluates the tilted normalizer and unnormalized KL numerator using analytic truncated Gaussian moments where $g$ is affine or zero, and adaptive quadrature in the transition interval. Both diagnostics solve the tail root separately, check the derivative against a centered difference with step $10^{-4}$, and check curvature, slack, gap and time arithmetic.

\begin{table}[htbp]
\centering
\caption{Executed floating-point diagnostics at $m=0.5$, $\varepsilon=0.4$. Rounded values; neither column is an interval certificate. The numerical agreement is illustrative, not part of the theorem.}
\label{tab:diag}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Hinge quadrature & Truncated Gaussian \\
\midrule
$z$ & $0.253347103136$ & $0.253347103136$\\
$R$ & $2.29967889835$ & $2.29967889835$\\
$B$ & $0.0320923773337$ & $0.0320923773337$\\
$\E_qg$ & $1.35776084485\times10^{-4}$ & $1.35776084485\times10^{-4}$\\
$\E_qg'$ & $4.78093956191\times10^{-4}$ & $4.78093956191\times10^{-4}$\\
$c$ & $6.77019885799\times10^{-5}$ & $6.77019885799\times10^{-5}$\\
Centered difference & $-6.77019890843\times10^{-5}$ & $-6.77019886680\times10^{-5}$\\
$a$ & $0.25$ & $0.25$\\
$b(a)$ & $-5.39465821517\times10^{-5}$ & $-5.39465821552\times10^{-5}$\\
$h$ & $3.0517578125\times10^{-5}$ & $3.0517578125\times10^{-5}$\\
$q_*(A)$ & $0.399988208134$ & $0.399988208134$\\
$J_*$ & $0.0320835472288$ & $0.0320835472288$\\
$\delta$ & $1.17918656812\times10^{-5}$ & $1.17918656815\times10^{-5}$\\
$\Delta$ & $2.11568714312\times10^{-6}$ & $2.11568714312\times10^{-6}$\\
$D$ & $0.503431567296$ & $0.503431567296$\\
$\tau_0$ & $1.43750938095\times10^6$ & $1.43750938095\times10^6$\\
\bottomrule
\end{tabular}
\end{table}

Both scripts completed with their assertions satisfied. The selections correspond to $n=1$ and $j=15$, and the driving curvature is at least $0.75$. The independent truncated-Gaussian computation gives the probability and work terms of Eq.~\eqref{eq:threshold} approximately as $1.81132\times10^5$ and $1.43751\times10^6$, respectively. The static decrease is about $8.83010\times10^{-6}$, larger than $2\Delta\simeq4.23137\times10^{-6}$. The large sufficient time reflects a very small constructed gap and conservative tracking estimate, not an observed crossover.

The calculations use ordinary double-precision numerical routines, not rigorous interval arithmetic. The displayed rounded time is not itself a certified sufficient rational duration independently of numerical uncertainty. Both routines are specialized to this example, with finite root brackets and iteration limits; they are not a universal numerical algorithm for every allowed parameter. No stochastic trajectory simulation or time-dependent PDE numerical solve is performed. The proof uses the exact symbolic definitions and terminating selections, not any decimal in Table~\ref{tab:diag}.

\clearpage
\section{Discussion and limitations}
The curvature ceiling at the initial trap stiffness rules out variance compression irrespective of intermediate controls. A cyclic Gaussian cannot escape its mean-energy cost by choosing a non-Gaussian intermediate state. The curved likelihood perturbation is admissible because positive $a$ reduces rather than increases $U''$, and the lower cap has strict slack. A fixed, globally smooth perturbation with bounded force and a deterministic time schedule then supplies an actual non-Gaussian terminal state at finite duration, despite the return to a harmonic Hamiltonian.

We have not solved the global control problem, identified the optimal non-Gaussian law, established a sharp minimal duration, or shown that the threshold has optimal scaling. The argument is for fixed $0<m<1$, $0<\varepsilon<1/2$; it does not extrapolate uniformly as $m\uparrow1$ or $\varepsilon$ approaches either endpoint. The quench is part of the stipulated model and the readout occurs immediately after it; no stability under later relaxation is claimed. An externally imposed smaller force bound, an obligatorily smooth return without quench, a double-well memory stability requirement, higher-dimensional or inertial dynamics, and hardware limitations would define different problems. There is no experimental implementation claim. The analytic proof is independent of the floating-point examples or any unpublished input.

\paragraph{Reproducibility.}
The accompanying source archive contains the complete \LaTeX{} and bibliography, two deterministic diagnostic programs and their execution outputs, build instructions, and cryptographic manifests. No private research record is required to understand or reproduce the result.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}